\documentclass[a4paper,11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,xcolor,float}
\usepackage[margin=1in]{geometry}
\usepackage{url}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=green!35!black,urlcolor=blue!50!black]{hyperref}

\theoremstyle{plain}
\newtheorem{maintheorem}{Theorem}

\newtheorem{maincorollary}[maintheorem]{Corollary}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{theorem}[lemma]{Theorem}
\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}
\numberwithin{equation}{section}

\allowdisplaybreaks[2]

\newcommand{\PP}{\mathbb{P}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\e}{\mathrm{e}}

\newcommand{\eps}{\varepsilon}

\newcommand{\col}{q}                    
\newcommand{\Hc}{\mathcal{H}}           
\newcommand{\ct}{\mathcal{C}}           

\newcommand{\leanabstract}{ These results have been formally verified in Lean; for the last one, the bound for $q_J$ which follows from that theorem is an explicit hypothesis.}
\newcommand{\leanstatus}{\medskip\noindent\emph{Formal verification.} The following results have been proved formally in Lean~4 with the library Mathlib, without any hypothesis; the names of the formal theorems are given in parentheses. They are Theorem~\ref{thm:chi} (\texttt{theoremChi}, and \texttt{theoremWeak} for the values $n$ and $n+6$), Theorem~\ref{thm:sharp} (\texttt{theoremSharp}), Corollary~\ref{cor:groups} (\texttt{theoremGroups}), the last statement of Remark~\ref{rem:weak}, on the values of $r(J,\cdot)$ (\texttt{theoremWeak}), and Theorem~\ref{thm:AM} (\texttt{asratianMirumian}). The formal proof of Corollary~\ref{cor:groups} includes that of the theorem of \cite{GT} which it uses. Corollary~\ref{thm:main} (\texttt{theoremStrong}) has been proved with \eqref{eq:KKMO}, for all $\gamma<\frac1{96}$, as an explicit hypothesis; the theorem of \cite{KKMO} itself has not been formalized. In the formal Theorem~\ref{thm:chi}, $\col_J$ is replaced by any number $m$ such that the cells of $J$ can be divided into $n+m$ partial transversals, which is equivalent. The formal proofs have the same steps as Sections~\ref{sec:fact} to~\ref{sec:repair} and Appendix~\ref{app:AM}, with changes in the details, except that Lemma~\ref{lem:large} is replaced by another argument, which gives a similar bound. The data of Section~\ref{sec:numerics} are not part of the formal proof. The formal statements and proofs are in the folder \path{latin-superposition-spectrum/lean} of the repository \url{https://github.com/emmavine/asymptotic-combinatorics}.}
\newcommand{\originaltool}{Astra~6.3}

\newcommand{\programsplace}{The programs accompany the source files of this paper, in the folder \texttt{program}.}

\pdftrailerid{}
\hypersetup{pdftitle={The numbers of pairs in superpositions with a given Latin square},pdfauthor={Emma Vine},pdfdisplaydoctitle=true}

\begin{document}

\title[Superpositions with a given Latin square]{The numbers of pairs in superpositions\\ with a given Latin square}
\author{Emma Vine}
\email{emma.vine000@gmail.com}

\begin{abstract}
Let $J$ be a Latin square of order $n$, and let $r(J,K)$ be the number of different ordered pairs of symbols which appear when $J$ is superposed with another Latin square $K$ of the same order. It is between $n$ and $n^2$. The values which occur when both squares are free have been known since the work of Colbourn, Zhu and Zhang. Here $J$ is prescribed. Let $n+q_J$ be the least number of partial transversals into which the cells of $J$ can be divided. We prove that for large $n$ each integer from $n+8$ to $n^2-Cn(q_J+\sqrt{n\log n})$ occurs as $r(J,K)$ for some $K$, where $C$ is an absolute constant. The lower end is optimal: $n+7$ is impossible if $n$ is a prime number and $J$ is the addition table modulo $n$. If $J$ is the table of a group, then $q_J\le2$ for large $n$. For arbitrary $J$, a theorem of Kang, K\"uhn, Methuku and Osthus shows that the interval reaches $n^2-n^{5/3-\gamma}$, for every $\gamma<1/96$.\leanabstract
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{Results}
A \emph{Latin square} of order $n$ is an $n\times n$ array filled with $n$ symbols, such that every symbol occurs exactly once in each row and in each column. For two Latin squares $J$ and $K$ of order $n$, let $r(J,K)$ be the number of different pairs $(J(x,y),K(x,y))$, where $(x,y)$ runs over the $n^2$ cells. We have $n\le r(J,K)\le n^2$. The value $n$ is obtained if $K$ is $J$ with other names for the symbols, and $n^2$ if the squares are orthogonal; then $K$ is called an \emph{orthogonal mate} of $J$. The value $n+1$ is impossible (Section~\ref{ss:fact}).

If both squares are free, the possible values are known. Colbourn and Zhu \cite{CZ} and Zhu and Zhang \cite{ZZ} proved that for $n\ge7$ they are all the integers from $n$ to $n^2$ except $n+1$ and $n^2-1$. Here we prescribe $J$. This is a different problem: for instance, for every $n\notin\{1,3\}$ there are Latin squares of order $n$ without orthogonal mate \cite{WW,Eva}. Most values are nevertheless possible, for every $J$.

How far one can go depends on the partial transversals of $J$. A \emph{partial transversal} is a set of cells which are in different rows, in different columns and contain different symbols. Let $n+\col_J$ be the least number of partial transversals into which the cells of $J$ can be divided. An orthogonal mate exists if and only if $\col_J=0$. Our main theorem is the following.

\begin{maintheorem}\label{thm:chi}
There are absolute constants $C$ and $n_0$ such that for all $n\ge n_0$ and every Latin square $J$ of order $n$, every integer $r$ with
\[
 n+8\le r\le n^2-Cn\bigl(\col_J+\sqrt{n\log n}\bigr)
\]
is equal to $r(J,K)$ for some Latin square $K$ of order $n$. The values $n$ and $n+6$ are also possible.
\end{maintheorem}

\begin{maintheorem}\label{thm:sharp}
If $n$ is a prime number and $J$ is the addition table of $\Z/n$, then no Latin square $K$ satisfies $r(J,K)\in\{n+1,n+2,n+3,n+4,n+5,n+7\}$.
\end{maintheorem}

So the bound $n+8$ in Theorem~\ref{thm:chi} is optimal for every large prime number $n$, and hence in any statement for all large $n$ and all squares $J$. The upper end becomes explicit if we use what is known about partial transversals.

\begin{maincorollary}\label{thm:main}
Let $0<\gamma<\frac1{96}$. There is $n_0$ such that for all $n\ge n_0$ and every Latin square $J$ of order $n$, every integer $r$ with
\[
 n+8\le r\le n^2-n^{5/3-\gamma}
\]
is equal to $r(J,K)$ for some Latin square $K$ of order $n$.
\end{maincorollary}

This follows from a theorem of Kang, K\"uhn, Methuku and Osthus on edge colourings of hypergraphs (Section~\ref{ss:input}). For the tables of groups more is known, and the interval is longer.

\begin{maincorollary}\label{cor:groups}
There are absolute constants $C$ and $n_0$ such that if $n\ge n_0$ and $J$ is the multiplication table of a group of order $n$, then every integer $r$ with
\[
 n+8\le r\le n^2-Cn\sqrt{n\log n}
\]
is equal to $r(J,K)$ for some Latin square $K$ of order $n$.
\end{maincorollary}
\begin{proof}
For large $n$ the cells of the table can be divided into $n+2$ partial transversals, or into $n$, by \cite[Theorem~B]{GT}; for abelian groups this was known before, see \cite{GHM}. So $\col_J\le2$, and Theorem~\ref{thm:chi} applies.
\end{proof}

For example, let $n$ be a large prime number and $J$ the addition table of $\Z/n$. Then the values between $n$ and $n^2-Cn\sqrt{n\log n}$ are exactly $n$, $n+6$ and the integers from $n+8$ on. It is conjectured that $\col_J\le2$ for all Latin squares $J$, by Cavenagh and Kuhl and by Besharati, Goddyn, Mahmoodian and Mortezaeefar (see \cite[Conjecture~1.7]{KKMO}). Under this conjecture, Corollary~\ref{cor:groups} is true for all Latin squares.

\subsection{What we use}\label{ss:input}
The proofs of Theorems~\ref{thm:chi} and~\ref{thm:sharp} are complete, apart from standard facts (Hall's theorem, the van der Waerden bound for permanents, Chernoff bounds, the Lov\'asz local lemma). One step in the proof of Theorem~\ref{thm:chi} is a published theorem of Asratian and Mirumian on edge colourings of bipartite graphs. Since we could not read the original paper, we include a short proof of the case which we need, in Appendix~\ref{app:AM}.

For Corollary~\ref{thm:main} we use one external theorem, whose proof we have not checked. By \cite[Corollary~1.6]{KKMO}, for $k=3$: if $0<\gamma<\frac1{96}$, then for large $n$ the edges of every $3$-uniform hypergraph on $3n$ vertices, with maximum degree at most $n$ and such that two vertices are in at most one common edge, can be coloured with $n+n^{2/3-\gamma}$ colours so that edges with the same colour are disjoint. The rows, columns and symbols of a Latin square $J$ are the vertices of such a hypergraph, whose edges are the cells, and a set of disjoint edges is a partial transversal. So
\begin{equation}\label{eq:KKMO}
 \col_J\le n^{2/3-\gamma}\qquad\text{for all Latin squares $J$ of order }n\ge n_0(\gamma).
\end{equation}
This application is mentioned in \cite[Section~1.3.2]{KKMO}. Corollary~\ref{cor:groups} and Remark~\ref{rem:weak} below use the companion paper \cite{GT}, a preprint which has not been peer reviewed.

\begin{proof}[Proof of Corollary~\ref{thm:main}]
Choose $\gamma'$ with $\gamma<\gamma'<\frac1{96}$, and use \eqref{eq:KKMO} with $\gamma'$. For large $n$ we have $Cn(\col_J+\sqrt{n\log n})\le n^{5/3-\gamma}$, and Theorem~\ref{thm:chi} applies.
\end{proof}

\begin{remark}\label{rem:weak}
The theorem of \cite{KKMO} can be avoided if a much weaker bound is sufficient. Let $J$ be any Latin square of order $n$. Consider the hypergraph whose vertices are the $n^2$ cells and the $3n^2$ pairs $(i,v)$, where $1\le i\le n$ and $v$ is a row, a column or a symbol, and whose edges are the $n^3$ sets $\{e,(i,x),(i,y),(i,z)\}$, where $e$ is the cell in the row $x$ and the column $y$, and $z$ is its symbol. A set of disjoint edges defines $n$ disjoint partial transversals. We apply \cite[Proposition~4.2]{GT}, which analyses a random greedy procedure, with all weights equal to $\frac1n$. Each row, each column and each symbol has $n$ cells, and by this proposition one can achieve that at most $\frac12n^{1-2\cdot10^{-6}}$ of them are in no partial transversal. So each remaining cell has a common row, column or symbol with at most $\frac32n^{1-2\cdot10^{-6}}$ others. We divide the remaining cells greedily into at most $\frac32n^{1-2\cdot10^{-6}}+1$ partial transversals. Hence $\col_J\le\frac32n^{1-2\cdot10^{-6}}+1$ for large $n$, and by Theorem~\ref{thm:chi} all integers from $n+8$ to $n^2-n^{2-10^{-6}}$ are values of $r(J,\cdot)$, for every Latin square $J$ of large order $n$.
\end{remark}

\subsection{Related work}\label{ss:credit}
We have found no earlier theorem on the values of $r(J,K)$ for a prescribed square $J$, but our search was not exhaustive. Belyavskaya studied $r$-orthogonality \cite{Bel76,Bel82,Bel91}, in connection with the \emph{partial admissibility} of a quasigroup, which is a property of one square. We have not been able to read these papers, and some of our statements may overlap with them. We know \cite{CZ,ZZ,WW,Eva} only through their abstracts or reviews, or through \cite{Bereg}. For a random square $K$, it is shown in the preprint \cite{Sup} that the number $r(J,K)$ is close to $(1-\e^{-1})n^2$, with fluctuations of order $n$; the methods are different.

\leanstatus

\subsection{The idea}\label{ss:idea}
Each new symbol of $K$ occupies a set of $n$ cells of $J$, one in each row and column. So we have to divide the cells of $J$ into $n$ such sets, and to control how many symbols of $J$ each of them meets. We divide the symbols of $J$ into a small set and a large one, and treat the cells of the two sets separately. For the large set we produce a division in which almost all the $n$ cells of each new symbol contain different old symbols; it is obtained from a division into partial transversals by a repair. We join it to the trivial division by a path with short steps. The number of pairs changes along this path, in a way which we do not control, but by at most $3n$ at each step. The small set is used to fill the gaps: its symbols can be rearranged so as to give every excess from $8$ to $4n$. The delicate part is to start this interval at $8$, for an arbitrary square $J$, because in some squares, such as the addition tables of prime order, the smallest rearrangements are impossible.

\subsection{Conventions}
$\log$ is the natural logarithm. We say that a statement is true for $n$ large if it is true for $n\ge n_0$, where $n_0$ does not depend on $J$.

\section{Factorizations and their excess}\label{sec:fact}

\subsection{Definitions}\label{ss:fact}
Let $J$ be a Latin square of order $n$. We denote the symbols of $J$ by small letters, and by the corresponding capital letter the bijection from the rows to the columns whose graph is the set of the cells which contain the symbol: the cell $(x,Ax)$ contains $a$. The cells form the edges of the complete bipartite graph between the rows and the columns. For a set $S$ of $h$ symbols, let $G_S$ be the graph of the cells which contain a symbol of $S$; it is $h$-regular. A \emph{factor} is a set of $n$ cells with one cell in each row and each column; we also regard it as a bijection from the rows to the columns. A \emph{factorization} of $G_S$ is a partition of its cells into $h$ factors. Since every regular bipartite graph has a factorization (by Hall's theorem),
\begin{equation}\label{eq:extend}
 \text{all sets of disjoint factors contained in $G_S$ can be extended to a factorization of $G_S$.}
\end{equation}

For a factor $F$ let $d(F)$ be the number of the symbols of $J$ on $F$. The \emph{excess} of a factorization is
\[
 e=\sum_F(d(F)-1),\qquad 0\le e\le h(h-1).
\]
We say that $S$ \emph{realises} $e$ if $G_S$ has a factorization of excess $e$. Then every set which contains $S$ realises $e$, because the other symbols can be left unchanged. If $S_1,S_2$ are disjoint and realise $e_1$, $e_2$, then $S_1\cup S_2$ realises $e_1+e_2$. The factorizations of the whole set of cells, with a name for each factor, are the Latin squares $K$ of order $n$, and
\begin{equation}\label{eq:r}
 r(J,K)=n+e .
\end{equation}

The excess $1$ is impossible: one factor would contain exactly two symbols and each other one only one symbol, that is all its $n$ cells; then only one symbol would be left for the first factor. Two disjoint factors can be exchanged on some rows as follows.

\begin{lemma}\label{lem:exchange}
Let $N$ and $D$ be disjoint factors, where $D$ is the set of all cells which contain a symbol $d$, and $N$ does not contain $d$. Let $I$ be a set of rows, neither empty nor containing all rows, which is a union of cycles of the permutation $N^{-1}D$. Then exchanging the cells of $N$ and $D$ in the rows of $I$ gives two factors, and the sum of the numbers $d(F)-1$ increases by $1+s$, where $s$ is the number of symbols which $N$ contains both in a row of $I$ and in a row outside $I$.
\end{lemma}
\begin{proof}
$I$ is invariant under $N^{-1}D$, so $N$ and $D$ map $I$ to the same set of columns. The new factors contain $d$ and the symbols of $N$ on $I$, respectively $d$ and the symbols of $N$ outside $I$.
\end{proof}

\subsection{Three lemmas}

\begin{lemma}\label{lem:steps}
Any two factorizations of $G_S$ are connected by a sequence of factorizations of $G_S$ in which each step replaces at most three factors. Each step changes the excess by at most $3(h-1)$, where $h=|S|$.
\end{lemma}
\begin{proof}
A factorization is a proper edge colouring of the $h$-regular bipartite graph $G_S$ with $h$ colours, up to the names of the colours. So the first statement is a case of the theorem of Asratian and Mirumian \cite{AM}, which is proved in Appendix~\ref{app:AM} (Theorem~\ref{thm:AM}). For the second one, $1\le d(F)\le h$ for every factor.
\end{proof}

\begin{lemma}\label{lem:large}
Every set of $h$ symbols realises an excess which is at least $\frac{h^2}{2\e^2}-h$.
\end{lemma}
\begin{proof}
By the van der Waerden bound (theorem of Egorychev and Falikman) a $j$-regular bipartite graph with $n+n$ vertices has at least $j^nn!/n^n\ge(j/\e)^n$ perfect matchings. Choosing the factors one after the other, we see that there are at least $\prod_{j=1}^h(j/\e)^n\ge(h/\e^2)^{hn}$ factorizations of $G_S$ with numbered factors. Suppose that $\sum_Fd(F)\le M$ for all of them. A numbered factorization is determined by the sets of symbols on its factors, for which there are at most $2^{h^2}$ choices, and by the symbol of each factor in each row. By the inequality between the geometric and the arithmetic mean, there are at most $2^{h^2}(M/h)^{hn}$ factorizations. As $h\le n$, we get $M\ge2^{-h/n}h^2/\e^2\ge\frac{h^2}{2\e^2}$.
\end{proof}

\begin{lemma}\label{lem:interval}
Let $S$ and $S'$ be disjoint sets of symbols, and $h=|S'|$. Suppose that $S$ realises all integers from $u$ to $v$, that $v-u+1\ge3(h-1)$, and that $S'$ realises $E$. Then $S\cup S'$ realises all integers from $u$ to $v+E$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:steps} there is a sequence $0=e_0,e_1,\dots,e_l=E$ of excesses which are realised by $S'$, with $|e_i-e_{i-1}|\le3(h-1)$. So $S\cup S'$ realises all the integers in the intervals $[u+e_i,v+e_i]$. Two consecutive ones overlap, or no integer lies between them. So the union of these intervals contains all integers from $u$ to $v+E$.
\end{proof}

\section{Small excesses}\label{sec:small}

\begin{proposition}\label{prop:small}
There is an absolute constant $M_0$ such that, for $n$ large, every Latin square of order $n$ has a set of at most $M_0$ symbols which realises each of the excesses $6,8,9,10,11,12,13$.
\end{proposition}

This section proves the proposition, and Theorem~\ref{thm:sharp}. We fix the square $J$. Except in the proof of Theorem~\ref{thm:sharp}, where only Lemma~\ref{lem:ham}(a) is used, we suppose that $n$ is large.

\subsection{Hamiltonian pairs}
For two different symbols $a,t$ the permutation $T^{-1}A$ of the rows has no fixed point. The pair $\{a,t\}$ is \emph{Hamiltonian} if $T^{-1}A$ is a cycle of length $n$; this does not depend on the order of the two symbols, and means that $G_{\{a,t\}}$ is a Hamilton cycle.

\begin{lemma}\label{lem:ham}
\begin{enumerate}
\item[(a)] There is a factor which contains exactly the two symbols $a,t$ if and only if the pair $\{a,t\}$ is not Hamiltonian. More precisely, if $F$ is a factor which contains only $a$ and $t$, then the set of the rows in which it contains $t$ is a union of cycles of $T^{-1}A$.
\item[(b)] A pair which is not Hamiltonian realises $2$.
\item[(c)] Three symbols which are pairwise Hamiltonian realise $6$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Let $F=T$ on $I$ and $F=A$ outside $I$. This is a bijection if and only if $T(I)=A(I)$, that is, if $I$ is invariant under $T^{-1}A$.

(b) Choose $I$ in (a) neither empty nor the set of all rows. The two factors contain two symbols each.

(c) The $3$-regular graph of the three symbols has at least $(3/\e)^n>3$ perfect matchings, so there is a factor which is not one of the three symbols. By (a) it contains three symbols. Extend it to a factorization. The two other factors contain more than one symbol, because all three symbols have lost a cell, and not exactly two, by (a). So the excess is $3\cdot2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sharp}]
In the addition table of $\Z/n$ we have $Ax=a-x$, so $T^{-1}A$ is the map $x\mapsto x+t-a$. If $n$ is a prime number, all pairs of symbols are Hamiltonian. Consider a factorization of all cells. Remove the factors which contain only one symbol, and these symbols. There remain $k$ factors, which divide the cells of $k$ symbols. If $k=0$, the excess is $0$. Otherwise each of these factors contains at least three symbols, by Lemma~\ref{lem:ham}. So $k\ge3$ and the excess is at least $2k$. For $k=3$ it is $6$, and for $k\ge4$ at least $8$. Use \eqref{eq:r}.
\end{proof}

\subsection{The basic constructions}\label{ss:basic}
Let $\{t,a\}$ be a Hamiltonian pair and $x$ a row. Put
\begin{equation}\label{eq:setting}
 P=T^{-1}A,\quad y=Px,\quad z=P^2x,\quad b=J(z,Tx),\quad c=J(x,Tz).
\end{equation}
The rows $x,y,z$ are different, and the cells $(x,Ty)$ and $(y,Tz)$ contain $a$. The symbols $b$ and $c$ are different from $t$ and $a$: for instance $b=a$ would give $P^3x=x$. We write $(x\,y\,z)$ for the cyclic permutation $x\mapsto y\mapsto z\mapsto x$ of the rows, and products of maps are compositions. Let
\[
 N_1=T(x\,y\,z).
\]
This factor contains $a$ in the rows $x$ and $y$, $b$ in the row $z$, and $t$ in the other rows.

If $\{t,c\}$ is a Hamiltonian pair, then $b\ne c$; otherwise $T^{-1}C$ would exchange $x$ and $z$.

\begin{lemma}\label{lem:direct}
Every factorization of $G_{\{t,a,b\}}$ which contains $N_1$ has an excess $e_1\in\{4,5,6\}$. If $\{t,c\}$ is Hamiltonian and $e_1<6$, then the pair $\{a,b\}$ is not Hamiltonian.
\end{lemma}
\begin{proof}
$N_1$ contains the three symbols, so each of the two other factors contains at least two of them. This gives the first statement. If $e_1<6$, one of these factors, $F$, contains exactly two symbols. They are not $t,a$. Suppose that they are $t,b$. The cells of $t$ which are not in $N_1$ are in the rows $x,y,z$, and in the row $z$ the cell of $b$ is in $N_1$. So the rows in which $F$ contains $t$ form a subset of $\{x,y,z\}$ which contains $z$ and, by Lemma~\ref{lem:ham}(a), is a union of cycles of $T^{-1}B$. This permutation maps $z$ to $x$. So it maps $x$ to $y$ or to $z$. In the first case $Bx=Ty=Ax$, which is impossible. In the second case $Bx=Tz$, and $b=c$, which is also impossible. So $F$ contains exactly $a$ and $b$.
\end{proof}

\begin{lemma}\label{lem:two}
Suppose that $\{t,c\}$ is Hamiltonian, and let $N_0=T(x\,z)$. This factor contains $c$ in the row $x$, $b$ in the row $z$, and $t$ in the other rows. Every factorization of $G_{\{t,b,c\}}$ which contains $N_0$ has an excess $e_0\in\{5,6\}$, and $e_0=6$ if the three symbols are pairwise Hamiltonian. In such a factorization, exchange the cells of $N_0$ and of $A$ in the rows $x,y$. Then $N_0$ becomes $N_1$, and $A$ becomes $M=A(x\,y)$, which contains $c$ in the row $x$, $t$ in the row $y$ and $a$ in the other rows. The excess increases by $2$. If moreover $f\notin\{t,a,b,c\}$ and $\{a,f\}$ is Hamiltonian, then an exchange between $M$ and $F$ increases the excess by $2$ again.
\end{lemma}
\begin{proof}
As $b\ne c$, $N_0$ contains three symbols, and the two other factors at least two each. One of them contains $t$ in one of the rows $x,z$. If it contains only one further symbol $s\in\{b,c\}$, then the set of its rows with the symbol $t$ is a union of cycles of the permutation belonging to $t$ and $s$, and it is contained in $\{x,z\}$. So this permutation exchanges $x$ and $z$, that is $J(x,Tz)=J(z,Tx)=s$, against $b\ne c$. So this factor contains three symbols and $e_0\ge5$. If the symbols are pairwise Hamiltonian, no factor contains exactly two symbols, and $e_0=6$.

The columns of $N_0$ in the rows $x,y$ are $Tz,Ty$, and those of $A$ are $Ty,Tz$. After the exchange we have $N_1$ and $M$. The symbols of $N_0$ in the rows $x,y$ are $c$ and $t$, and outside they are $b$ and $t$. So Lemma~\ref{lem:exchange} gives an increase of $2$.

For the last statement, $M^{-1}F=(x\,y)A^{-1}F$, and $A^{-1}F$ is a cycle of length $n$. So $M^{-1}F$ consists of two cycles, one through $x$ and one through $y$. The first one contains another row, since otherwise $Fx=Mx=Tz$ and $f=c$; the second one contains another row, since otherwise $Fy=My=Ty$ and $f=t$. Exchange on the rows of the first cycle. The only symbol of $M$ which occurs in both cycles is $a$.
\end{proof}

Let $d\notin\{t,a,b\}$ be a symbol such that $\{t,d\}$ is Hamiltonian. We say that $d$ is \emph{favourable} for $(t,a,x)$ if the cycle $T^{-1}D$, started at $x$, meets $y$ before $z$. Then $d\ne c$, because $T^{-1}C$ maps $x$ directly to $z$.

\begin{lemma}\label{lem:favourable}
If $d$ is favourable for $(t,a,x)$, then we can exchange $N_1$ and $D$ in such a way that the excess increases by $3$. For another choice of the rows it increases by $2$ instead.
\end{lemma}
\begin{proof}
Let $Q=T^{-1}D$. Then $N_1^{-1}D=(x\,y\,z)^{-1}Q$. Starting from $x$, this permutation follows $Q$ up to the row before $y$, and then returns to $x$, because $(x\,y\,z)^{-1}$ maps $y$ to $x$ and fixes the rows different from $x,y,z$. In the same way it follows $Q$ from $y$ up to the row before $z$, and from $z$ up to the row before $x$. So it has three cycles, one through each of the rows $x,y,z$. Each cycle contains a further row: otherwise $Qx=y$, $Qy=z$ or $Qz=x$, that is $d=a$, $d=a$ or $d=b$. In the further rows $N_1$ contains $t$. So the symbols of $N_1$ on the three cycles are $\{a,t\}$, $\{a,t\}$ and $\{b,t\}$. Lemma~\ref{lem:exchange} gives an increase of $3$ for the cycle through $x$, and of $2$ for the cycle through $z$.
\end{proof}

\subsection{Squares in which almost all pairs are Hamiltonian}\label{ss:almost}
In this subsection $\mu$ is a constant, and $\Hc$ is a set of at least $n-\mu$ symbols of $J$ such that all pairs of symbols of $\Hc$ are Hamiltonian. We suppose that $n$ is large in terms of $\mu$. Then $n$ is odd: if $n$ were even and $t,a,d\in\Hc$, the cycles $T^{-1}A$ and $T^{-1}D$ of length $n$ would be odd permutations, and $A^{-1}D=(T^{-1}A)^{-1}T^{-1}D$ would be even, but it is also a cycle of length $n$. Let $\Hc^c$ be the set of the other symbols.

\begin{lemma}\label{lem:even}
At most six symbols of $\Hc$ realise $6$, $8$, $10$ and $12$.
\end{lemma}
\begin{proof}
Two disjoint triples realise $12$, by Lemma~\ref{lem:ham}(c). For the other values it is enough to find $t\ne a$ in $\Hc$ and a row $x$ such that $b,c\in\Hc$: then Lemma~\ref{lem:two}, with any further symbol $f\in\Hc$, gives $6$, $8$ and $10$.

Choose $t$, $a$ and $x$ uniformly at random and independently among all symbols and rows, and define $y,z,b,c$ by \eqref{eq:setting}, also if $t=a$. For given $a,x$, the row $y=T^{-1}Ax$ is uniformly random, hence so are the column $Tz=Ay$ and the symbol $c$. So $t\notin\Hc$, $a\notin\Hc$, $c\notin\Hc$ and $t=a$ have probabilities $O(1/n)$. It remains to show that $b\in\Hc$ with probability at least $\frac12-o(1)$.

For a row $v$ let $L_t(v)=\{T^{-1}Gv:g\in\Hc^c\}$. Let $v=P^2x=z$; for given $t$ and $a$ this is a uniformly random row. We have $b\in\Hc^c$ if and only if $Tx=Gv$ for some $g\in\Hc^c$. So
\[
 \beta:=\PP(b\in\Hc^c)=\PP\bigl(P^{-2}v\in L_t(v)\bigr).
\]
This probability does not change if we exchange $t$ and $a$. Then $P$ becomes $P^{-1}$, and $L_t(v)$ becomes $L_a(v)=P^{-1}L_t(v)$. So also $\beta=\PP(P^3v\in L_t(v))$. On the other hand, $P^3v$ is a uniformly random row for given $t,a$, so $\beta=\PP(Pv\in L_t(P^3v))$. If both events
\[
 P^3v\in L_t(v)\qquad\text{and}\qquad Pv\in L_t(P^3v)
\]
occur, then $Pv$ is in the set $\bigcup_{u\in L_t(v)}L_t(u)$, which has at most $\mu^2$ elements and depends only on $t$ and $v$. For given $t$ and $v$ the row $Pv=T^{-1}Av$ is uniformly random. So both events occur with probability at most $\mu^2/n$, and $2\beta\le1+\mu^2/n$.
\end{proof}

\begin{lemma}\label{lem:count}
Consider the quadruples $(t,a,d,x)$, where $t,a,d\in\Hc$ are different symbols and $x$ is a row such that $c\in\Hc$ and $d$ is favourable for $(t,a,x)$. Their number is at least $\delta n^{10/3}$, where $\delta>0$ is an absolute constant.
\end{lemma}
\begin{proof}
For each $t\in\Hc$ choose a symbol $d_t\in\Hc\setminus\{t\}$, and let $Q_t=T^{-1}D_t$, a cycle of length $n$. For rows $u,v$ let $\ell_t(u,v)\in\{0,\dots,n-1\}$ be the number of steps from $u$ to $v$ along this cycle. For $a\in\Hc\setminus\{t\}$ and $P=T^{-1}A$ let
\[
 w_t(a)=\frac1n\sum_x\ell_t(x,P^2x).
\]

\emph{A lower bound for the sum of all $w_t(a)$.} Number the rows from $0$ to $n-1$ along the cycle $Q_t$, starting anywhere, and let $\sigma_t(u)$ be the number of $u$. Then $\ell_t(u,v)$ is $\sigma_t(v)-\sigma_t(u)$, plus $n$ if this is negative. So $w_t(a)$ is the number of the rows $x$ with $\sigma_t(P^2x)<\sigma_t(x)$. As $(A^{-1}T)^2=P^{-2}$, we see in the same way that $w_a(t)$ is the number of the rows $x$ with $\sigma_a(P^2x)>\sigma_a(x)$. Since $n$ is odd, $P^2$ is a cycle of length $n$. Cut this cycle between $x$ and $P^2x$ if $x$ is counted in $w_t(a)$ or in $w_a(t)$. We obtain at most $w_t(a)+w_a(t)$ arcs, and along each arc $\sigma_t$ increases and $\sigma_a$ decreases. So for each pair $\{t,a\}$ the rows are divided into at most $w_t(a)+w_a(t)$ classes, on each of which the orders defined by $\sigma_t$ and $\sigma_a$ are opposite.

Now let $t,a,g\in\Hc$ be different. Two different rows are not in the same class for all three pairs, since three orders of two rows are not pairwise opposite. So $n$ is at most the product of the three numbers of classes, and one of them is at least $n^{1/3}$. Sum over all triples in $\Hc$. Each pair is in $|\Hc|-2$ triples, so
\[
 \sum_{t\ne a}w_t(a)\ge\frac1{|\Hc|-2}\binom{|\Hc|}3n^{1/3}=\frac{|\Hc|(|\Hc|-1)}6\,n^{1/3}.
\]

\emph{Favourable rows.} The cycle $Q_t$, started at $x$, meets $y=Px$ before $z=P^2x$ if and only if $\ell_t(x,y)+\ell_t(y,z)=\ell_t(x,z)$; otherwise the left side is $\ell_t(x,z)+n$. So the number of the rows $x$ for which this is true is
\[
 \sum_x\Bigl(1+\frac{\ell_t(x,P^2x)-\ell_t(x,Px)-\ell_t(Px,P^2x)}n\Bigr)=n+w_t(a)-\frac2n\sum_x\ell_t(x,Px).
\]
For a given row $x$, the rows $T^{-1}Ax$, where $a$ runs over all symbols different from $t$, are all the rows different from $x$, so the sum of the numbers $\ell_t(x,T^{-1}Ax)$ is $\frac{n(n-1)}2$. Summing over $a\in\Hc\setminus\{t\}$, we find that the number of pairs $(a,x)$ with the required order is at least
\[
 n(|\Hc|-1)+\sum_aw_t(a)-n(n-1)\ge\sum_aw_t(a)-\mu n .
\]
Sum over $t\in\Hc$: for every choice of the symbols $d_t$ there are at least $\frac17n^{7/3}$ triples $(t,a,x)$ with the required order, for $n$ large. Take the mean over independent and uniformly random $d_t\in\Hc\setminus\{t\}$, and multiply by $|\Hc|-1$. So there are at least $\frac18n^{10/3}$ quadruples $(t,a,d,x)$ with $t,a,d\in\Hc$, $a\ne t\ne d$, such that $T^{-1}D$, started at $x$, meets $y$ before $z$. Those with $d=a$ or $d=b$ are at most $2n^3$. Those with $c\notin\Hc$ are at most $\mu n^3$, since for given $a,x$ the symbol $c$ determines $t$, as we have seen in the proof of Lemma~\ref{lem:even}.
\end{proof}

\begin{lemma}\label{lem:oddH}
A bounded number of symbols realises $9$, $11$ and $13$.
\end{lemma}
\begin{proof}
\emph{The values $11$ and $13$.} Take a quadruple of Lemma~\ref{lem:count}. The pair $\{t,c\}$ is Hamiltonian. Construct $N_0$ and extend it, with the excess $e_0$ of Lemma~\ref{lem:two}. If $e_0=5$, add $6$ or $8$, realised by symbols of $\Hc\setminus\{t,b,c\}$; Lemma~\ref{lem:even} can be applied to this set. If $e_0=6$, exchange with $A$, then exchange $N_1$ with $D$ with an increase of $3$ (Lemma~\ref{lem:favourable}). This gives $6+2+3=11$. The factor $M$ has not been touched by the last exchange. Choose $f\in\Hc\setminus\{t,a,b,c,d\}$ and exchange $M$ with $F$. This gives $13$.

\emph{The value $9$.} Suppose that no set of at most six symbols realises $9$. For a quadruple of Lemma~\ref{lem:count}, extend $N_1$ to a factorization of $G_{\{t,a,b\}}$. If its excess $e_1$ were $6$, the exchange with $D$ would give $9$. So $e_1<6$, and by Lemma~\ref{lem:direct} the pair $\{a,b\}$ is not Hamiltonian. In particular $b\in\Hc^c$. So there are at most $\mu n^2$ possible triples $(t,x,b)$. For given $(t,x,b)$ and $a$ there are at most $n$ symbols $d$. Hence, for $n$ large, there is a triple $(t,x,b)$ which occurs together with at least four symbols $a$. Fix such a triple and let $\mathcal A$ be the set of these symbols $a$.

The rows $x$ and $z=B^{-1}Tx$ and the symbol $c=J(x,Tz)\in\Hc$ are the same for all $a\in\mathcal A$, and $c\notin\mathcal A$. Let $Q=T^{-1}C$, a cycle of length $n$. Then $Qx=z$. Let $w=Qz$; the rows $x,z,w$ are different. So the data \eqref{eq:setting} for $t$, for $c$ in place of $a$, and for the same row $x$, are the rows $x,z,w$ and a symbol $b'=J(w,Tx)$, and possibly another symbol in place of $c$, which we do not need. We have $b'\ne b$, because $w\ne z$.

At most two symbols $a\in\mathcal A$ satisfy $T^{-1}Ax=w$ or $T^{-1}Aw=x$. Let $a_*\in\mathcal A$ be another one. Then $a_*\ne b'$ by the second condition, $a_*\ne c$, and $a_*$ is favourable for $(t,c,x)$: the cycle $P_*=T^{-1}A_*$ maps $x$ to $P_*x$ and then to $P_*^2x=z$, and $w$ is different from these three rows, so it is met after $z$.

Let $N'_1=T(x\,z\,w)$, extend it to a factorization of $G_{\{t,c,b'\}}$, and let $e'_1\in\{4,5,6\}$ be its excess (Lemma~\ref{lem:direct}). By Lemma~\ref{lem:favourable} an exchange with $A_*$ can increase the excess by $3$ or by $2$. If $e'_1=6$ we obtain $9$. If $e'_1$ is $4$ or $5$ we obtain $7$. In this case choose $a_0\in\mathcal A$ different from $a_*$ and $b'$. The pair $\{a_0,b\}$ is not Hamiltonian and realises $2$, and it is disjoint from $\{t,c,b',a_*\}$, since $b\notin\Hc$ and $b\ne b'$. So we obtain $9$ again, against our assumption.
\end{proof}

\subsection{A small odd excess in every square}

\begin{lemma}\label{lem:odd}
For $n$ large, every Latin square of order $n$ has a set of at most four symbols which realises an odd excess which is at most $9$.
\end{lemma}
\begin{proof}
Suppose first that $G_{\{t,a,b\}}$ is not connected for some three symbols. Let $I$ be the set of the rows of one component. Replace the factors $T,A,B$ by $A,B,T$ in the rows of $I$ only. Each new factor contains two symbols, and the excess is $3$. From now on we suppose that $G_{\{t,a,b\}}$ is connected for all triples. This means that $T^{-1}A$ and $T^{-1}B$ generate a transitive group on the rows.

Then the permutations $T^{-1}D$, for all pairs of symbols, do not all consist of cycles of length $2$. Otherwise $T^{-1}A$, $T^{-1}B$ and $A^{-1}B$ would be involutions, so the first two would commute, and the orbits of the group which they generate would have at most four elements.

Among all cycles of length at least $3$ of all these permutations, choose one of least length; let it be a cycle of $T^{-1}D$ on the set $V$ of rows, and let $Q=T^{-1}D$. Let $x,y\in V$ be different and let $a$ be the symbol with $T^{-1}Ax=y$. Put $P=T^{-1}A$.

\emph{Case 1: $a\ne d$ and $Py=x$ for some $x,y$.} The factor $N=T(x\,y)$ contains $a$ in the rows $x,y$ and $t$ in the others. With the remaining cells of $a$ and $t$ the excess is $2$. We have $N^{-1}D=(x\,y)Q$, so the cycle $Q$ on $V$ is divided into two cycles, one through $x$ and one through $y$. Each of them contains another row, since $d\ne a$. Exchange $N$ and $D$ on the rows of the first one. The symbols $a$ and $t$ occur on both sides, so the excess becomes $2+3=5$.

\emph{Case 2: $a\ne d$ and $z=Py\notin V$ for some $x,y$.} Let $N=T(x\,y\,z)$ and $b=J(z,Tx)$. The factor $N$ contains $a$ in the rows $x,y$ and $b$ in the row $z$, and $t$ in the others. We have $b\ne t$, and $b\ne d$, because $Qz=x$ is impossible for $z\notin V$; but $b=a$ is possible. Extend $N$ to a factorization of $G_{\{t,a,b\}}$, whose excess is at most $6$. If it is odd, the proof is complete. Suppose that it is even. The permutation $N^{-1}D=(x\,y\,z)^{-1}Q$ has a cycle through $x$ which contains neither $y$ nor $z$: starting from $x$, it follows $Q$ up to the row before $y$, and returns to $x$. This cycle contains another row, since $d\ne a$. So $N$ contains the symbols $a$ and $t$ on it. Outside, $N$ contains $a$ in the row $y$, and $t$ in some row, for instance $Qz$: this row is not in $V$ and is different from $z$. If $b\ne a$, the symbol $b$ occurs only in the row $z$. So the exchange of $N$ and $D$ on this cycle increases the excess by $3$, and we obtain an odd number which is at most $9$.

\emph{Otherwise}, for all different $x,y\in V$, if $a\ne d$, then $Py\in V\setminus\{x\}$. The same is true for $a=d$, since $|V|\ge3$. Apply this again to the rows $y$ and $Py$, and so on: the cycle of $P$ through $x$ is contained in $V$. Its length is at least $3$, so it is all of $V$ by the choice of $V$. If we fix $x$ and let $y$ vary, we get $|V|-1\ge2$ symbols $a$ for which $T^{-1}A$ maps $V$ to itself. If $V$ were not the set of all rows, two of them together with $t$ would give a graph which is not connected. So $V$ is the set of all rows, all pairs $\{t,a\}$ are Hamiltonian, and $n$ is the least length of a cycle of length at least $3$. So we can repeat the argument with any other symbol in place of $t$, and with $t$ in place of $d$. Either we find a small odd excess, or all pairs of symbols are Hamiltonian.

In the last case take a quadruple of Lemma~\ref{lem:count}, where $\Hc$ is the set of all symbols. By Lemma~\ref{lem:direct} the excess $e_1$ is $6$, and by Lemma~\ref{lem:favourable} the four symbols $t,a,b,d$ realise $9$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:small}]
Suppose that there are $20$ disjoint pairs of symbols which are not Hamiltonian. The four symbols of Lemma~\ref{lem:odd} meet at most four of them. By Lemma~\ref{lem:ham}(b) the other ones realise all even numbers up to $32$, and with the odd excess of Lemma~\ref{lem:odd} we obtain $9$, $11$ and $13$. These symbols are at most $44$.

Otherwise choose a maximal family of disjoint pairs which are not Hamiltonian. It has at most $19$ members. The set $\Hc$ of the other symbols satisfies the assumptions of Section~\ref{ss:almost} with $\mu=38$. By Lemmas~\ref{lem:even} and~\ref{lem:oddH} all the required values are realised by sets of bounded size. Take their union.
\end{proof}

\section{From small excesses to an interval}\label{sec:ampl}

\begin{proposition}\label{prop:ampl}
For $n$ large, every Latin square of order $n$ has a set $S$ of at most $50\sqrt n$ symbols which realises $6$ and all integers from $8$ to $4n$.
\end{proposition}
\begin{proof}
Start with the set of Proposition~\ref{prop:small}. We add disjoint sets of symbols one after the other and use Lemma~\ref{lem:interval} each time. The value $6$ remains realised.

First add $150$ sets of three symbols. Each of them realises an excess which is at least $2$, because there is a factor different from the three symbols, as in the proof of Lemma~\ref{lem:ham}(c), and the excess $1$ is impossible. The condition of Lemma~\ref{lem:interval} is that the interval already obtained contains at least $3\cdot2=6$ integers; this is true for the integers from $8$ to $13$. At the end all integers from $8$ to $313$ are realised.

Then add sets of $h=100,200,400,\dots$ symbols, up to the first $h\ge10\sqrt n$. By Lemma~\ref{lem:large} a set of $h$ symbols realises some $E\ge\frac{h^2}{2\e^2}-h$, and this is at least $3h$, because $h\ge100>8\e^2$. If the interval contains at least $3h$ integers before a step, it contains at least $6h$ integers after it, as the next step requires. The last step alone adds at least $\frac{100n}{2\e^2}-10\sqrt n\ge4n$. The sizes $h$ add up to less than $40\sqrt n$.
\end{proof}

\section{From partial transversals to factors}\label{sec:repair}

\subsection{The repair lemma}
The next lemma is about graphs only. Its proof follows a usual scheme: some colours are sacrificed at random, and their edges are used to complete all the other matchings at the same time, along short alternating paths.

\begin{lemma}\label{lem:repair}
There are absolute constants $C$ and $n_0$ with the following property. Let $n\ge n_0$, and let $G$ be a $d$-regular bipartite graph with parts $X$ and $Y$ of size $n$, where $d\ge\frac9{10}n$. Let the edges of $G$ be divided into matchings $M_1,\dots,M_{d+b}$, some of which may be empty. Then $G$ has a factorization into $d$ perfect matchings which contains different matchings $F_i$, for the indices $i$ in some subset of $\{1,\dots,d+b\}$, such that all but at most $Cn(b+\sqrt{n\log n})$ edges of $G$ are in one of the sets $M_i\cap F_i$.
\end{lemma}
\begin{proof}
Let $B=b+\sqrt{n\log n}$. If $B\ge\eps n$, where $\eps$ is an absolute constant, there is nothing to prove, for $C=1/\eps$. So we may suppose that $B\le\eps n$, where $\eps$ is as small as we need. We call the indices $i=1,\dots,d+b$ colours. Let $h_i=n-|M_i|$. Every vertex has degree $d$, so it is missed by exactly $b$ of the matchings, and $\sum_ih_i=nb$.

We fix a small absolute constant $\alpha\le\frac1{10}$, then a large absolute constant $C_1$, and then $\eps$. Let $p=C_1B/n$; it is less than $1$. Note that
\begin{equation}\label{eq:p}
 p^2n=\frac{C_1^2B^2}n\ge C_1^2\log n,\qquad pB\ge C_1\log n,\qquad\frac{\log n}{pn}\to0 .
\end{equation}

\emph{Demands.} A colour is \emph{bad} if $h_i>\alpha n$. There are at most $b/\alpha$ bad colours. For every other colour $i$ choose a bijection between the $h_i$ vertices of $X$ and the $h_i$ vertices of $Y$ which are missed by $M_i$. A \emph{demand} is a triple $(i,x,y)$, where $x$ and $y$ correspond to each other. There are at most $nb$ demands, and each vertex belongs to at most $b$ of them.

\emph{Reserves.} Choose four independent random sets $\ct_1,\dots,\ct_4$ of colours, where each colour is taken with probability $p$, and let $R_j$ be the set of the edges whose colour is in $\ct_j$. We claim that the following properties hold together with positive probability, for $n$ large.
\begin{enumerate}
\item[(P1)] $|\ct_1\cup\dots\cup\ct_4|\le10pn$, and every vertex is in at most $2pn$ edges of each $R_j$.
\item[(P2)] For every colour $i$ which is not bad, every $x\in X$ and every $y\in Y$, there are at least $\frac12p^2n$ edges $uv\in M_i$ (with $u\in X$, $v\in Y$) such that $xv\in R_1$ and $uy\in R_2$. The same is true with $R_3,R_4$ in place of $R_1,R_2$.
\item[(P3)] For every colour $i$ which is not bad and every $v\in Y$, at most $2ph_i+30\log n$ vertices $x$ missed by $M_i$ satisfy $xv\in R_1$. For every $u\in X$, at most $2ph_i+30\log n$ vertices $y$ missed by $M_i$ satisfy $uy\in R_4$.
\item[(P4)] For every $u\in X$, at most $4pnB$ demands $(i,x,y)$ are such that $u$ is in an edge $uv$ of $M_i$ and $xv\in R_1$. For every $v\in Y$, at most $4pnB$ demands $(i,x,y)$ are such that $v$ is in an edge $uv$ of $M_i$ and $uy\in R_4$.
\end{enumerate}
We use Chernoff bounds. The edges at one vertex have different colours. So in (P1) and (P3) we have sums of independent variables with values in $\{0,1\}$, and means at most $4p(d+b)$, $pn$ and $ph_i$; as $pn\ge C_1\sqrt{n\log n}$, the probabilities of the exceptions are small enough for all choices of $i,v,u$. In (P2) the edges $uv\in M_i$ such that $xv$ and $uy$ are edges of $G$ are at least $(1-\alpha)n-2(n-d)\ge\frac7{10}n$. For different $uv$ the colours of the edges $xv$ are different, and so are those of the edges $uy$; and $\ct_1$, $\ct_2$ are independent. So the number of the good edges $uv$ is a sum of independent variables with mean at least $\frac7{10}p^2n$, and by \eqref{eq:p}, if $C_1$ is large, the probability that it is less than $\frac12p^2n$ is at most $n^{-10}$. In (P4) let $u$ be given and let $W_c$ be the number of the demands $(i,x,y)$ such that $u$ is in an edge $uv\in M_i$ and $xv$ has the colour $c$. For given $i$ and $c$ there is at most one such $x$, so $W_c\le d+b\le2n$, and $\sum_cW_c\le nb\le nB$. The number in question is $\sum_{c\in\ct_1}W_c$, a sum of independent variables in $[0,2n]$ with mean at most $pnB$. It exceeds $4pnB$ with probability at most $\e^{-c_0pB}$, with an absolute constant $c_0>0$, and $pB\ge C_1\log n$. This proves the claim. We fix sets $\ct_j$ with these properties.

A colour is \emph{kept} if it is not bad and not in $\ct_1\cup\dots\cup\ct_4$. At most $b/\alpha+10pn=O(B)$ colours are not kept. From now on we consider only the demands of kept colours. Their matchings contain no edge of the sets $R_j$.

\emph{Random paths.} For each demand $(i,x,y)$ we choose, independently of the other demands, a random path
\[
 x,\ v_1,\ u_1,\ v_2,\ u_2,\ v_3,\ u_3,\ y
\]
where $u_1v_1,u_2v_2,u_3v_3$ are different edges of $M_i$, and $xv_1\in R_1$, $u_1v_2\in R_2$, $u_2v_3\in R_3$, $u_3y\in R_4$. First $u_2v_2$ is uniformly random in $M_i$. Then $u_1v_1$ is uniformly random among the possible edges, and then $u_3v_3$. By (P2), used for the vertices $x,v_2$ and for the vertices $u_2,y$, there are at least $\frac12p^2n-2\ge\frac13p^2n$ possible edges at each of the last two steps.

\emph{Loads.} The load of an edge $e$ of $G$ is the sum over the demands of the probability that $e$ is in the path of the demand. We show that all loads are at most $\eta=10^{-3}$, if $\alpha$ is small and $C_1$ is large. We use that $|M_i|\ge\frac n2$ for kept colours.

Let $e=uv\in M_i$, where $i$ is kept. Only the $h_i$ demands of the colour $i$ can use $e$. As the middle edge $u_2v_2$, it is used with probability at most $\frac2n$. As $u_1v_1$, it is used only if $xv\in R_1$ and $uv_2\in R_2$; by (P1) the second condition has probability at most $2pn\cdot\frac2n$, and then $e$ is chosen with probability at most $\frac3{p^2n}$. So this has probability at most $\frac{12}{pn}$, and by (P3) it is possible for at most $2ph_i+30\log n$ demands. The same is true for $u_3v_3$. So the load of $e$ is at most
\[
 \frac{2h_i}n+\frac{24}{pn}\bigl(2ph_i+30\log n\bigr)\le50\alpha+\frac{720\log n}{pn}.
\]

Let $e=uv$ be in some $R_j$. If $e$ is the first edge $xv_1$ of the path, then $x=u$, and there are at most $b$ demands with this $x$; the edge $u_1v_1$ is determined by $v_1=v$, so the probability is at most $\frac{12}{pn}$. The last edge of the path is treated in the same way. If $e=u_1v_2$, then $u_1v_1$ and $u_2v_2$ are the edges of $M_i$ at $u$ and at $v$, which has probability at most $\frac2n\cdot\frac3{p^2n}$, and $xv_1\in R_1$, which by (P4) is true for at most $4pnB$ demands. If $e=u_2v_3$, then $u_2v_2$ and $u_3v_3$ are the edges of $M_i$ at $u$ and at $v$, and $u_3y\in R_4$; the same bound holds. So the load of $e$ is at most
\[
 2\cdot\frac{12B}{pn}+2\cdot\frac6{p^2n^2}\cdot4pnB=\frac{72B}{pn}=\frac{72}{C_1}.
\]
This proves the claim.

\emph{Disjoint paths.} For two different demands consider the event that their paths have a common edge. Such an event depends only on two of the independent random paths. For a given demand, the sum over all other demands of the probabilities of these events is at most $7\eta$: condition on the path of the given demand, and use the loads of its seven edges. So for each event, the sum of the probabilities of the events which have a demand in common with it is at most $14\eta<\frac14$. By the Lov\'asz local lemma, with positive probability no two paths have a common edge. Fix such paths.

\emph{Exchange.} For every kept colour $i$, remove from $M_i$ the edges $u_1v_1,u_2v_2,u_3v_3$ of the paths of all its demands, and add the four other edges of these paths. For a given $i$ the ends $x,y$ of the demands are different vertices missed by $M_i$, and the inner vertices of different paths are different, since the paths have no common edge in $M_i$. So we obtain a perfect matching $F_i$. The matchings $F_i$ are disjoint, because the added edges are not in kept colours and belong to only one path. The rest of $G$ is regular and has a factorization. The edges which are not in one of the sets $M_i\cap F_i$ are those of the colours which are not kept, at most $O(B)\cdot n$, and the removed edges, at most $3nb$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:chi}}
Let $S$ be the set of Proposition~\ref{prop:ampl}, and let $S'$ be the set of the other symbols. Then $d=|S'|\ge n-50\sqrt n$, and $G=G_{S'}$ is $d$-regular. Divide the cells of $J$ into $n+\col_J$ partial transversals. Their restrictions to $G$ are $n+\col_J=d+b$ matchings, where $b\le\col_J+50\sqrt n$. Lemma~\ref{lem:repair} gives a factorization of $G$. The cells of $M_i\cap F_i$ belong to one partial transversal, so they contain different symbols. Hence $\sum_Fd(F)\ge\sum_i|M_i\cap F_i|$, and $S'$ realises some
\[
 E\ge dn-d-Cn\bigl(\col_J+50\sqrt n+\sqrt{n\log n}\bigr)\ge n^2-C'n\bigl(\col_J+\sqrt{n\log n}\bigr).
\]
The set $S$ realises all integers from $8$ to $4n$, and $4n-7\ge3(d-1)$. By Lemma~\ref{lem:interval} the set of all symbols realises all integers from $8$ to $4n+E$. The set $S$ also realises $6$, and $r(J,J)=n$. By \eqref{eq:r} this proves Theorem~\ref{thm:chi}.\qed

\section{Numerical data}\label{sec:numerics}

\programsplace\ They are not part of the proofs. The program \texttt{check\_small.py} checks the constructions of Section~\ref{sec:small} on explicit squares, with excesses computed from the definition. It verifies Lemmas~\ref{lem:direct}, \ref{lem:two} and~\ref{lem:favourable}, under their exact assumptions and for random choices of the symbols and of the row, on squares isotopic to addition tables of prime order, where all pairs are Hamiltonian, and on random squares of orders between $7$ and $13$; on the latter $e_0$ and $e_1$ take the values $5$ and $6$. It also checks the identities in the proof of Lemma~\ref{lem:count}, and follows the case analysis of Lemma~\ref{lem:odd} for $48$ random squares of orders between $9$ and $20$; the odd excesses which it finds are $3$, $5$ and $9$.

The program \texttt{spectrum.cpp} searches, for a few fixed squares $J$ of small order, Latin squares $K$ with many different values of $r(J,K)$. It moves in the set of Latin squares by random refactorizations of three symbols, three rows or three columns. Table~\ref{tab:data} shows the result. A value which was not met may be possible, except those of Theorem~\ref{thm:sharp} and $n+1$. For the addition tables of order $7$, $11$ and $13$ the search met all the values up to $n+12$ except those excluded by Theorem~\ref{thm:sharp}. So this description of the smallest values, which we have proved for large $n$, may well be true for all prime numbers $n\ge7$. Near $n^2$ the search is not efficient.

\begin{table}[ht]
\centering
\begin{tabular}{r l c c r}
\toprule
$n$ & $J$ & values $e\le12$ not met & all $r$ met from $n+13$ to & $n^2$\\
\midrule
$7$ & $\Z/n$ & $1, 2, 3, 4, 5, 7$ & $43$ & $49$\\
$7$ & random & $1, 3$ & $46$ & $49$\\
$8$ & $\F_2^3$ & $1$ & $58$ & $64$\\
$8$ & random & $1, 3$ & $58$ & $64$\\
$9$ & $\Z/n$ & $1$ & $75$ & $81$\\
$9$ & random & $1, 3$ & $73$ & $81$\\
$11$ & $\Z/n$ & $1, 2, 3, 4, 5, 7$ & $107$ & $121$\\
$11$ & random & $1, 3$ & $106$ & $121$\\
$13$ & $\Z/n$ & $1, 2, 3, 4, 5, 7$ & $144$ & $169$\\
$13$ & random & $1, 3$ & $143$ & $169$\\
\bottomrule
\end{tabular}
\medskip
\caption{A search for squares $K$ with $r(J,K)=n+e$, for fixed $J$.}\label{tab:data}
\end{table}

\appendix
\section{Steps which change three matchings}\label{app:AM}

Let $X$ and $Y$ be sets with $n$ elements, and let $G$ be an $h$-regular bipartite multigraph between $X$ and $Y$. We consider divisions of the edges of $G$ into $h$ perfect matchings $F_1,\dots,F_h$, which we regard as bijections from $X$ to $Y$, with numbered \emph{colours} $c=1,\dots,h$.

\begin{theorem}[Asratian and Mirumian \cite{AM}, for regular multigraphs]\label{thm:AM}
Let $F$ and $F'$ be two such divisions of the same multigraph $G$. There is a sequence of divisions of $G$ into perfect matchings which begins with $F$ and ends with $F'$, and in which each step changes at most three of the matchings.
\end{theorem}

The theorem in \cite{AM} concerns proper edge colourings of any bipartite multigraph with as many colours as its maximum degree. A shorter proof was given by Asratian \cite{Asr}. We have not been able to read these two papers, and we know the statement through \cite[Theorem~4.4]{AC}. The case above was proved in another language by Yamaguchi, Ogawa and Takemura: Theorem~2.1 of \cite{YOT}, for $r=n\ge3$ in the notation of that paper, says that the toric ideal of the Birkhoff model is generated by binomials of degree two and three; by the fundamental theorem on Markov bases, this is a statement on sequences in which each step replaces at most three matrices. We give a proof in order to make this paper complete, and we do not claim that it is new. Its idea, to follow an alternating cycle by means of auxiliary improper colourings which can be corrected on few colours, is that of \cite[Section~3]{AC}, where it is used for alternating paths and for some alternating cycles.

\begin{proof}
A \emph{colouring} assigns to each colour $c$ a map $g_c$ from $X$ to $Y$, such that for all $x$ and $y$ the number of colours $c$ with $g_c(x)=y$ is the multiplicity of the edge $xy$ in $G$. It is \emph{proper} if all maps $g_c$ are bijective. Let $d_c(y)$ be the number of $x$ with $g_c(x)=y$. We use two facts.

\emph{(a) If $d_a(y)+d_b(y)\le2$ for all $y\in Y$ except possibly one, for which the sum is at most $3$, then the union of the classes $a$ and $b$ contains a perfect matching.} Let $A\subset X$, and let $N$ be the set of its neighbours in this union. Then $2|A|\le\sum_{y\in N}(d_a(y)+d_b(y))\le2|N|+1$, so $|A|\le|N|$, and Hall's theorem applies.

\emph{(b) If $d_a(y)+d_b(y)=2$ for all $y$, then the classes $a$ and $b$ can be coloured again with the colours $a$ and $b$ so that both become bijective.} By (a) the union contains a perfect matching, and the rest is also one.

Let $U$ be a set of colours such that $F_c=F'_c$ for all $c\notin U$. We use induction on $|U|$; if $U=\varnothing$ there is nothing to prove. Let $t\in U$. It suffices to transform the matching of the colour $t$ into $P=F'_t$ by steps which change at most three matchings, all with colours in $U$. Let $T=F_t$, and suppose that $T\ne P$. Consider a cycle in the union of $T$ and $P$: different vertices $x_0,\dots,x_{m-1}\in X$ and $y_0,\dots,y_{m-1}\in Y$, where $m\ge2$, with
\[
 T(x_j)=y_j,\qquad P(x_j)=y_{j+1},\qquad y_m=y_0 .
\]
For $0\le j\le m$ let $T_j$ be the map which agrees with $P$ on $x_0,\dots,x_{j-1}$ and with $T$ on all other vertices. So $T_0=T$, and $T_m$ is bijective and agrees with $P$ on more vertices than $T$ does. For $0<j<m$ the map $T_j$ does not take the value $y_0$, takes the value $y_j$ twice and all other values once.

We construct, for $0<j<m$, a colouring $\chi_j$ which agrees with $F$ for all colours outside $U$ and has the following property for some colour $s\in U$, $s\ne t$, which is the same for all $j$:
\begin{equation}\label{eq:invariant}
 \parbox{.84\textwidth}{the class $t$ is $T_j$; the class $s$ does not take the value $y_j$, takes the value $y_0$ twice and all other values once; all the other classes are bijective.}
\end{equation}
Then $d_s+d_t=2$ everywhere, and by (b) there is a proper colouring $\varphi_j$ which agrees with $\chi_j$ except for the colours $s$ and $t$.

\emph{Beginning.} The edge $x_0y_1$ has the colour $t$ in $F'$. As $F$ and $F'$ agree outside $U$, it also has a colour $s\in U$ in $F$, and $s\ne t$ because $T(x_0)=y_0\ne y_1$. Exchange the values of the classes $s$ and $t$ at $x_0$. This gives $\chi_1$.

\emph{From $j$ to $j+1$, where $0<j<m$.} In the same way the edge $x_jy_{j+1}$ has a colour $r\in U$ in $\chi_j$, and $r\ne t$ because $T_j(x_j)=y_j\ne y_{j+1}$. Exchange the values of the classes $r$ and $t$ at $x_j$. The class $t$ becomes $T_{j+1}$, and the class $r$ now takes the value $y_j$ at $x_j$ instead of $y_{j+1}$.

If $r=s$, then the class $s$ takes the value $y_j$ once, and the value $y_{j+1}$ once less than before. If $r\ne s$, then the class $r$ takes the value $y_j$ twice and does not take the value $y_{j+1}$. So in the union of the classes $r$ and $s$ all degrees are $2$, except that they are $1$ at $y_{j+1}$ and $3$ at $y_0$ if $j+1<m$. By (a) this union contains a perfect matching. We give the colour $r$ to its edges, and the colour $s$ to the remaining edges. In both cases, if $j+1<m$ we have a colouring $\chi_{j+1}$ with the property \eqref{eq:invariant}. If $j+1=m$, all classes are bijective, and we have a proper colouring $\varphi_m$ whose class $t$ is $T_m$.

The colourings $\chi_j$ and $\chi_{j+1}$, or $\varphi_m$ if $j+1=m$, differ only for the colours $r$, $s$, $t$. So consecutive elements of the sequence $F,\varphi_1,\dots,\varphi_{m-1},\varphi_m$ differ for at most three colours, all of them in $U$. In the last one the class $t$ agrees with $P$ on more vertices than before. We repeat this until the class $t$ is $P$, and then remove $t$ from $U$.
\end{proof}

\section*{Declaration}

\emph{Use of AI tools.} This work relies heavily on AI systems. The results and their first proofs were found by \originaltool. The proofs were then checked, simplified in several places and rewritten, and the text, the programs and the bibliography were prepared, with Claude Opus~5.6 (Anthropic), used through Claude Code. The proof in Appendix~\ref{app:AM} and Remark~\ref{rem:weak} were found with Claude Opus~5.6. The formal proofs in Lean were written with Claude Opus~5.6 and Claude Sonnet~5.6. The author directed the work. The proofs have been reread critically by separate AI agents. These rereadings are not a substitute for peer review: no human expert has checked the paper.

\bibliographystyle{alphaurl}
\bibliography{references}

\end{document}